\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\IfFileExists{inconsolata.sty}{%
  \usepackage[scaled=0.88]{inconsolata}%
}{%
}
\usepackage{microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{subcaption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{listings}

\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=NavyBlue,
  citecolor=ForestGreen!75!black,
  urlcolor=NavyBlue
}
\usepackage[nameinlink,noabbrev]{cleveref}

\lstdefinelanguage{Lean4}{
  morekeywords=[1]{def,theorem,let,in,if,then,else,fun,by},
  morekeywords=[2]{Nat,Bool,List,Prop,Type,true,false},
  morecomment=[l]{--},
  morecomment=[s]{/-}{-/},
  sensitive=true,
  basicstyle=\footnotesize\ttfamily,
  keywordstyle=[1]\bfseries\color{NavyBlue},
  keywordstyle=[2]\color{BrickRed!80!black},
  commentstyle=\itshape\color{ForestGreen!65!black},
  columns=fullflexible,
  keepspaces=true,
  showstringspaces=false,
  mathescape=true,
  frame=single,
  rulecolor=\color{black!22},
  backgroundcolor=\color{black!2},
  xleftmargin=0.6em,
  xrightmargin=0.6em,
  aboveskip=0.7\baselineskip,
  belowskip=0.7\baselineskip,
  literate=
    {->}{{$\to$}}2
    {<=}{{$\le$}}2
    {/\\}{{$\wedge$}}2
    {\\/}{{$\vee$}}2
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\code}[1]{\ifmmode\text{\ttfamily\small #1}\else{\ttfamily\small #1}\fi}
\newcommand{\us}{\textunderscore\allowbreak}

\title{\textbf{Littlewood $2$-Cores of Young Diagrams and a Machine-Checked Improvement to Van Voorhis's Sorting Networks}}

\author{Anton Totomanov\\
\small Independent Researcher \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0006-9055-602X}{0009-0006-9055-602X}\\
\small \texttt{totomanov@protonmail.com}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $S(N)$ denote the minimum number of compare-exchange gates in an $N$-input sorting network. Within the divide-sort-merge family of size $\frac{1}{4}N(\log_2 N)^2 + c\,N\log_2 N + O(N)$, Van Voorhis's 1974 bounds $S(256) \le 3{,}651$ and $c_{\mathrm{VV}} \approx -0.395367$ on $N = 4^{2^k}$ have stood unimproved for over five decades. In the same paper, Van Voorhis deferred the proofs of Constructions~2--6 to an unpublished report and remarked without proof that parity-split Young diagrams satisfy stronger corner inequalities than his linear bounds. We prove this quadratic Littlewood $2$-core inequality and complete it with a single diagonal-chain bound to obtain an exact necessary and sufficient characterization of all reachable quadrant zero-counts $\mathcal{R}(2r, 2c)$, removing an exact asymptotic fraction $1/10$ of the linear skew polytope volume. Exploiting this quadratic geometry yields a $180^\circ$ dual-symmetric $835$-comparator four-quadrant merger on $16 \times 16$ that fails on $556$ pure quadratic $2$-core violations while sorting every reachable diagram, giving $f(16, 16) \le 1{,}719$ and $S(256) \le 3{,}639$. Reconstructing and seeding Van Voorhis's Constructions~1--6 lowers the secondary constant on $N = 4^{2^k}$ to $c = c_{\mathrm{VV}} - \frac{3}{256} \approx -0.407086$ and gives $S(65{,}536) \le 3{,}864{,}267$. Every theorem in this chain, including Knuth's zero-one principle and Van Voorhis's previously unpublished Constructions~1--6, is machine-checked in Lean~4 with zero external dependencies.
\end{abstract}


\section{Introduction}
\label{sec:intro}

A \emph{comparator network} on $N$ wires is a finite sequence of compare-exchange gates $(a, b)$ with $0 \le a < b < N$. Applying $(a, b)$ to a vector $v$ replaces $(v_a, v_b)$ by $(\min(v_a, v_b), \max(v_a, v_b))$. The network is a \emph{sorting network} if it places every input vector in non-decreasing order; by Knuth's zero-one principle~\cite{knuth1998}, sorting all $2^N$ binary vectors in $\{0, 1\}^N$ is both necessary and sufficient. The \emph{size} $L$ is the number of comparators, the \emph{depth} $D$ is the minimum number of parallel layers of wire-disjoint comparators, and $S(N)$ denotes the minimum size of an $N$-input sorting network.

Explicit sorting networks for every practical wire count follow the divide-sort-merge paradigm of Batcher~\cite{batcher1968}, Van Voorhis~\cite{vanvoorhis1971a,vanvoorhis1971b,vanvoorhis1974}, and Drysdale and Young~\cite{drysdale1975}, attaining size
\begin{equation}
\label{eq:asymp-form}
S(N) = \frac{1}{4} N (\log_2 N)^2 + c\, N \log_2 N + O(N).
\end{equation}
Because Miltersen, Paterson, and Tarui~\cite{miltersen1996} proved that every $(n, n)$-merging network requires at least $n\log_2 n - O(n)$ comparators, the leading term $\frac{1}{4}N(\log_2 N)^2$ is an information-theoretic barrier for merge-based architectures. Constructive progress within divide-sort-merge is therefore measured by the secondary constant $c$ and by concrete benchmarks such as $N = 256$ and $N = 65{,}536$.

Van Voorhis's 1974 paper~\cite{vanvoorhis1974} established the strongest explicit construction in this family by sorting an $M \times M$ grid along columns and rows to produce a binary \emph{Young diagram}, then merging it recursively by splitting into four parity quadrants of size $(M/2) \times (M/2)$ with zero-counts $(z_{00}, z_{01}, z_{10}, z_{11})$. His Constructions~1--6 yielded $f(16, 16) \le 1{,}731$, $S(256) \le 3{,}651$, $S(65{,}536) \le 3{,}873{,}483$, and $c_{\mathrm{VV}} \approx -0.395367$ on $N = 4^{2^k}$, leaving two open ends in the paper itself: the proofs of Theorem~3 and Constructions~2--6 were deferred to an unpublished IBM report~\cite[Ref.~13]{vanvoorhis1974}, and the concluding section remarked without proof that the parity imbalance $\Delta = (z_{00} + z_{11}) - (z_{01} + z_{10})$ satisfies stronger corner bounds than the six linear inequalities used in his construction.

The geometry behind that unproved remark is elementary. Coloring the $0$-entries of a $2r \times 2c$ Young diagram like a checkerboard by $(i + j) \bmod 2$ makes $\Delta$ the signed excess of even-colored over odd-colored cells. Peeling off any $2$-cell domino from the boundary removes one cell of each color, preserving $\Delta$ until only the unique triangular staircase $2$-core remains inside both the $0$-region and the $1$-region. Consequently, large $|\Delta|$ is geometrically impossible near the top or bottom boundaries of the $4rc$-wire array: the worst-case skews between the four quadrants never occur in the boundary pockets, allowing substantial gate compression there.

This observation drives a single, self-contained chain of results:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Exact $2$-core characterization.} We prove the quadratic parity-corner inequality $\frac{1}{2}|\Delta|(|\Delta| - 1) \le \min(z_{11}, rc - z_{00})$ (\Cref{thm:parity-corner}) and add a single diagonal-chain bound $z_{00} - z_{11} \le r + c - 1$ to obtain a necessary and sufficient characterization of all reachable quadrant tuples $\mathcal{R}(2r, 2c)$ (\Cref{thm:exact-iff}). Summing the lattice points yields exact closed forms for both the linear polytope and $\mathcal{R}(2r, 2r)$, proving that the $2$-core law removes an exact asymptotic fraction $1/10$ of the $4$-dimensional polytope volume (\Cref{cor:enum}).
\item \emph{Improved $16 \times 16$ merger and $S(256) \le 3{,}639$.} On $16 \times 16$, a $180^\circ$ dual-symmetric $835$-gate four-quadrant merger yields $f(16, 16) \le 1{,}719$ and $S(256) \le 3{,}639$, beating Van Voorhis's 1974 bound by $12$ comparators (\Cref{thm:s256}). A forensic test over all $27{,}873$ tuples in the linear skew polytope proves that this merger fails on $556$ pure quadratic $2$-core violations that satisfy every linear skew and linear corner bound, confirming that the $12$-gate gain genuinely relies on the quadratic law.
\item \emph{Rescuing Van Voorhis's Constructions~1--6 and asymptotic improvement on $N = 4^{2^k}$.} We reconstruct and prove Van Voorhis's unpublished Theorem~3 and Constructions~2--6 (identifying the boundary-repair mechanism needed in Construction~6, \Cref{rem:vv-c6}). Seeding the recursion with $f(16, 16) \le 1{,}719$ gives, for every $k \ge 2$ and $N = 4^{2^k}$,
\[
S(N) \le S_{\mathrm{VV}}(N) - \left(\frac{3}{256}\log_2 N - \frac{3}{64}\right) N,
\]
lowering the secondary constant to $c = c_{\mathrm{VV}} - \frac{3}{256} \approx -0.407086$ and yielding $S(65{,}536) \le 3{,}864{,}267$ (\Cref{thm:asymp-vv}).
\item \emph{Zero-dependency Lean~4 certification.} Every theorem above (the $2$-core characterization, $f(16, 16) \le 1{,}719$, $S(256) \le 3{,}639$, Van Voorhis's Constructions~1--6, the $N = 4^{2^k}$ family, and a constructive proof of Knuth's zero-one principle) is machine-checked inside the Lean~4.35.0 kernel with zero external imports (\Cref{sec:verify}).
\end{enumerate}

A companion note~\cite{totomanov2026periodic} develops a separate boundary-shift optimization for periodic merging templates $F(4, d)$, yielding analytic corner pruning on $2d \times 2d$ grids, a dense $N = 16^k$ family ($c = -617/1536$), and depth-tuned $N = 256$ networks down to $(3{,}711, 34)$. None of those periodic-template constructions are needed here: every theorem in the present paper flows directly from the Littlewood $2$-core characterization through $S(256) \le 3{,}639$ into Van Voorhis's $N = 4^{2^k}$ recursion.

\subsection{Related Work}
\label{sec:related}

Batcher~\cite{batcher1968} introduced odd-even and bitonic merging networks, achieving $c = -0.250$ and $S(256) \le 3{,}839$ at depth $36$. Gale and Karp~\cite{galekarp1970} proved that sorting the columns of a row-sorted matrix preserves row order, providing the monotonicity foundation for multi-dimensional merge networks. Green~\cite{green1972} (recorded in Knuth~\cite[Section~5.3.4, p.~229]{knuth1998}) constructed a $16$-input sorter of size $60$ and depth $10$, yielding $S(256) \le 3{,}725$ via pairwise merging. Van Voorhis~\cite{vanvoorhis1971a,vanvoorhis1971b,vanvoorhis1972,vanvoorhis1974} developed $[g, d]$ periodic merging (reaching $S(256) \le 3{,}673$ and $c \approx -0.37$ in~\cite[Table~3]{vanvoorhis1971b}) and introduced square-grid Young merging in~\cite{vanvoorhis1974}, obtaining $f(8, 8) \le 221$, $f(16, 16) \le 1{,}731$, $S(256) \le 3{,}651$, $S(65{,}536) \le 3{,}873{,}483$, and $c_{\mathrm{VV}} \approx -0.395367$ on $N = 4^{2^k}$. Independently, Drysdale and Young~\cite{drysdale1975} improved multi-way divide-sort-merge to $c \approx -0.386$ and $S(256) \le 3{,}657$. On the lower-bound side, Miltersen, Paterson, and Tarui~\cite{miltersen1996} showed $M(n, n) \ge n\log_2 n - O(n)$ for $(n, n)$-merging networks, confirming that $\frac{1}{4}N(\log_2 N)^2$ is tight for merge-based architectures.

Exact size optimality is known only for small wire counts: Codish, Cruz-Filipe, Frank, and Schneider-Kamp~\cite{codish2016} proved $S(9) = 25$ and $S(10) = 29$ via SAT (with Coq proof-checker extraction in~\cite{cruzfilipe2017}), and Harder~\cite{harder2020} established $S(11) = 35$ and $S(12) = 39$. Optimal depth is known through $N = 16$~\cite{bundala2014}, whereas $S(16) \le 60$ remains an upper bound, and search tables through $N = 64$~\cite{dobbelaere2024} do not improve $c$ or $S(256)$. Asymptotically, the Ajtai--Koml\'os--Szemer\'edi (AKS) network~\cite{aks1983} and refinements~\cite{paterson1990,chvatal1992,seiferas2009,goodrich2014} achieve $O(N\log N)$ size. On the formal-verification side, Th\'ery~\cite{thery2022} formalized bitonic and odd-even merge sorting networks in Coq/SSReflect, Eberl and Lammich~\cite{eberl2024} formalized parallel shear sort in Isabelle/HOL, and Irving~\cite{irving2026} formalized AKS in Lean~4 with Mathlib. Even Chv\'atal's non-constructive AKS constant crosses below $\frac{1}{4}N(\log_2 N)^2$ only past $N > 2^{3{,}662}$, and the formalized AKS constant crosses only past $N \approx 2^{2.82 \times 10^{64}}$; our construction improves concrete explicit networks at every $N = 4^{2^k} \ge 256$.

\section{Parity-Split Young Diagrams and Littlewood \texorpdfstring{$2$}{2}-Cores}
\label{sec:young}

A binary matrix $M$ on $R \times C$ is a \emph{Young diagram} if whenever $0 \le r_1 \le r_2 < R$, $0 \le c_1 \le c_2 < C$, and $M(r_1, c_1) = 1$, we also have $M(r_2, c_2) = 1$. Following Van Voorhis~\cite{vanvoorhis1974}, merging a $2r \times 2c$ Young diagram reduces to sorting its four $r \times c$ parity submatrices recursively and then merging the four resulting sorted sequences. Because each sorted quadrant is determined solely by its number of $0$-entries, the state entering the final four-quadrant merge is completely specified by the $4$-tuple $(z_{00}, z_{01}, z_{10}, z_{11}) \in \{0, \dots, rc\}^4$, where
\[
M_{ab}(i, j) = M(2i + a, 2j + b) \qquad (a, b \in \{0, 1\})
\]
and $z_{ab}$ is the number of $0$-entries in $M_{ab}$. Let $\mathcal{R}(2r, 2c) \subseteq \N^4$ denote the set of all $4$-tuples realized by some $2r \times 2c$ binary Young diagram.

\begin{theorem}[Basic quarter-split invariants]
\label{thm:young-split}
Let $M$ be a $2r \times 2c$ binary Young diagram with parity quadrants $M_{ab}$ and zero-counts $z_{ab}$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt]
\item Each quadrant $M_{ab}$ is an $r \times c$ binary Young diagram.
\item The zero-counts satisfy $0 \le z_{00} - z_{01} \le r$, $0 \le z_{10} - z_{11} \le r$, $0 \le z_{00} - z_{10} \le c$, and $0 \le z_{01} - z_{11} \le c$, hence $0 \le (z_{00} + z_{01}) - (z_{10} + z_{11}) \le 2c$.
\item The complemented $180^\circ$ rotation $M^*(i, j) = 1 - M(2r - 1 - i, 2c - 1 - j)$ is also a $2r \times 2c$ Young diagram, mapping $(z_{00}, z_{01}, z_{10}, z_{11})$ to $(rc - z_{11}, rc - z_{10}, rc - z_{01}, rc - z_{00})$.
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) holds because $i \mapsto 2i + a$ and $j \mapsto 2j + b$ preserve order. In any sorted binary vector of length $2c$, the even positions hold at least as many $0$s as the odd positions and at most $1$ more; summing over $r$ rows gives the first two inequalities of~(2), and transposing $M$ gives the other two. Part~(3) holds because reversing both indices reverses $\le$ while complementing flips $0$ and $1$.
\end{proof}

\begin{figure}[t]
\centering
\begin{subfigure}[t]{0.42\linewidth}
\centering
\begin{tikzpicture}[scale=0.53, >=Latex]
\def\rowzeros{7,6,5,4,3,2,1,0}
\foreach \r [count=\ri from 0] in \rowzeros {
  \foreach \c in {0,...,7} {
    \pgfmathtruncatemacro{\pr}{mod(\ri,2)}
    \pgfmathtruncatemacro{\pc}{mod(\c,2)}
    \ifnum\c<\r
      \ifnum\pr=0
        \ifnum\pc=0 \fill[NavyBlue!20] (\c, 7-\ri) rectangle (\c+1, 8-\ri); \fi
        \ifnum\pc=1 \fill[TealBlue!22] (\c, 7-\ri) rectangle (\c+1, 8-\ri); \fi
      \else
        \ifnum\pc=0 \fill[BurntOrange!22] (\c, 7-\ri) rectangle (\c+1, 8-\ri); \fi
        \ifnum\pc=1 \fill[BrickRed!24] (\c, 7-\ri) rectangle (\c+1, 8-\ri); \fi
      \fi
      \node[font=\tiny\sffamily, text=black!85] at (\c+0.5, 7.5-\ri) {$0$};
    \else
      \fill[black!4] (\c, 7-\ri) rectangle (\c+1, 8-\ri);
      \node[font=\tiny\sffamily, text=black!40] at (\c+0.5, 7.5-\ri) {$1$};
    \fi
    \draw[black!35, very thin] (\c, 7-\ri) rectangle (\c+1, 8-\ri);
  }
}
\draw[very thick, black!85]
  (7,8) -- (7,7) -- (6,7) -- (6,6) -- (5,6) -- (5,5) -- (4,5) -- (4,4)
  -- (3,4) -- (3,3) -- (2,3) -- (2,2) -- (1,2) -- (1,1) -- (0,1) -- (0,0);
\draw[thick, black!75] (0,0) rectangle (8,8);
\foreach \i in {0,1,2,3} {
  \node[font=\scriptsize, anchor=east] at (-0.20, 7 - 2*\i) {$i{=}\i$};
}
\end{tikzpicture}
\subcaption{Extremal $8 \times 8$ staircase ($r{=}c{=}4$): \textcolor{NavyBlue}{$z_{00}{=}10$}, \textcolor{TealBlue!85!black}{$z_{01}{=}6$}, \textcolor{BurntOrange!90!black}{$z_{10}{=}6$}, \textcolor{BrickRed!85!black}{$z_{11}{=}6$}, $\Delta{=}4$, saturating $\binom{4}{2}{=}6$ on both sides.}
\label{fig:young-staircase}
\end{subfigure}\hfill
\begin{subfigure}[t]{0.54\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[
    width=\linewidth,
    height=5.9cm,
    xlabel={Parity imbalance $\Delta$},
    ylabel={Corner count $z_{11}$},
    xmin=-8.6, xmax=8.6,
    ymin=0, ymax=66,
    xtick={-8,-6,-4,-2,0,2,4,6,8},
    ytick={0,16,32,48,64},
    grid=major,
    grid style={black!8},
    label style={font=\footnotesize},
    tick label style={font=\scriptsize},
    axis line style={black!65}
]
\addplot[draw=none, fill=BrickRed!22] coordinates {
  (-8,0) (-7,0) (-6,0) (-5,0) (-4,0) (-3,0) (-2,0) (-1,0)
  (0,0) (1,0) (2,1) (3,2) (4,3) (5,4) (6,5) (7,6) (8,7)
  (8,28) (7,21) (6,15) (5,10) (4,6) (3,3) (2,1) (1,0)
  (0,0) (-1,0) (-2,1) (-3,3) (-4,6) (-5,10) (-6,15) (-7,21) (-8,28)
} -- cycle;

\addplot[draw=none, fill=BurntOrange!26] coordinates {
  (1,0) (8,0) (8,7) (1,0)
} -- cycle;

\addplot[draw=none, fill=NavyBlue!11] coordinates {
  (-8,28) (-7,21) (-6,15) (-5,10) (-4,6) (-3,3) (-2,1) (-1,0)
  (0,0) (1,0) (2,1) (3,3) (4,6) (5,10) (6,15) (7,21) (8,28)
  (7,36) (6,43) (5,49) (4,54) (3,58) (2,61) (1,63) (0,64)
  (-1,63) (-2,61) (-3,58) (-4,54) (-5,49) (-6,43) (-7,36) (-8,28)
} -- cycle;

\addplot[black!45, densely dotted, semithick] coordinates {(-8,56) (0,64) (8,56)};
\addplot[BurntOrange!90!black, dashed, thick] coordinates {(1,0) (8,7)};
\addplot[NavyBlue, very thick] coordinates {
  (-8,28) (-7,21) (-6,15) (-5,10) (-4,6) (-3,3) (-2,1) (-1,0)
  (0,0) (1,0) (2,1) (3,3) (4,6) (5,10) (6,15) (7,21) (8,28)
};
\addplot[NavyBlue, thick] coordinates {
  (-8,28) (-7,36) (-6,43) (-5,49) (-4,54) (-3,58) (-2,61) (-1,63)
  (0,64) (1,63) (2,61) (3,58) (4,54) (5,49) (6,43) (7,36) (8,28)
};
\addplot[only marks, mark=*, mark size=1.8pt, NavyBlue] coordinates {(-8,28) (8,28)};

\node[font=\scriptsize\bfseries, text=NavyBlue] at (axis cs:0,33.5) {Reachable $\mathcal{R}(16,16)$};
\node[font=\tiny, text=NavyBlue!85!black] at (axis cs:0,27.0) {$24{,}968$ tuples};
\node[font=\tiny, text=black!65, fill=white, inner sep=1pt, align=center] at (axis cs:-5.1,61.6) {Linear skew $64{-}|\Delta|$};
\node[font=\tiny\bfseries, text=BrickRed!85!black, align=center] at (axis cs:-5.8,5.2) {$2$-core cut\\($|\Delta|{\ge}3$)};
\node[font=\tiny, text=BurntOrange!90!black] at (axis cs:5.7,1.5) {Lin.\ corner};
\node[font=\tiny, text=NavyBlue] at (axis cs:5.8,28.0) {$(8,28)$};
\node[font=\tiny, text=NavyBlue] at (axis cs:-5.7,28.0) {$(-8,28)$};
\end{axis}
\end{tikzpicture}
\subcaption{Projection of $\mathcal{R}(16,16)$ onto $(\Delta, z_{11})$. The shaded \textcolor{BrickRed!85!black}{quadratic cut} ($|\Delta| \ge 3$) hosts the $556$ pure-quadratic failures of our $835$-gate merger.}
\label{fig:twocore-parabola}
\end{subfigure}
\caption{Littlewood $2$-core geometry of parity-split binary Young diagrams.}
\label{fig:twocore-geom}
\end{figure}

Linear skew inequalities alone miss a sharp quadratic obstruction on the parity imbalance $\Delta = (z_{00} + z_{11}) - (z_{01} + z_{10})$, whose contrapositive Van Voorhis~\cite[p.~926, Conclusions~(1)]{vanvoorhis1974} stated without proof. Coloring the $0$-entries of $M$ like a checkerboard by $(i + j) \bmod 2$ makes $M_{00}, M_{11}$ the even-colored cells and $M_{01}, M_{10}$ the odd-colored cells, so $\Delta$ is the signed excess of even over odd cells in the Ferrers diagram $\lambda$ of zeros. Removing any $2$-cell domino ($2$-rim-hook) from the boundary removes one cell of each color, leaving $\Delta$ invariant while shrinking $\lambda$ until only its unique triangular staircase $2$-core $\delta_k = (k, k-1, \dots, 1)$ remains ($k = 2|\Delta| - 1$ for $\Delta > 0$, or $k = 2|\Delta|$ for $\Delta < 0$). That staircase alone forces $\binom{|\Delta|}{2}$ zeros into $M_{11}$ (\Cref{fig:young-staircase}), and applying the same argument to the rotated $1$-diagram $M^*$ forces $\binom{|\Delta|}{2}$ ones into $M_{00}$.

Below we give an elementary, self-contained proof via row-pair parities (mirroring our Lean~4 proof) without invoking general partition-core machinery.

\begin{theorem}[Quadratic parity-corner inequality]
\label{thm:parity-corner}
Let $M$ be a $2r \times 2c$ binary Young diagram with quadrant zero-counts $z_{00}, z_{01}, z_{10}, z_{11}$, and set $\Delta = (z_{00} + z_{11}) - (z_{01} + z_{10})$. Then
\begin{equation}
\label{eq:parity-corner}
\frac{|\Delta|\,(|\Delta| - 1)}{2} \le \min(z_{11},\; rc - z_{00}).
\end{equation}
\end{theorem}
\begin{proof}
For each row $0 \le t < 2r$, let $\ell_t \in \{0, \dots, 2c\}$ be the number of $0$s in row $t$; since $M$ is a Young diagram, $2c \ge \ell_0 \ge \ell_1 \ge \dots \ge \ell_{2r-1} \ge 0$. Grouping rows into pairs $(2i, 2i+1)$ for $0 \le i < r$, write
\[
\ell_{2i} = 2q_i + a_i, \qquad \ell_{2i+1} = 2p_i + b_i,
\]
with $a_i, b_i \in \{0, 1\}$ and $q_i, p_i \in \{0, \dots, c\}$. Row $2i$ contributes $q_i + a_i$ zeros to $M_{00}$ and $q_i$ zeros to $M_{01}$, while row $2i+1$ contributes $p_i + b_i$ zeros to $M_{10}$ and $p_i$ zeros to $M_{11}$. Hence
\[
z_{00} = \sum_{i=0}^{r-1} (q_i + a_i), \quad
z_{11} = \sum_{i=0}^{r-1} p_i, \quad
\text{and} \quad
\Delta = \sum_{i=0}^{r-1} (a_i - b_i).
\]
Call a pair index $i \in \{0, \dots, r-1\}$ \emph{positive} if $a_i = 1$ and $b_i = 0$ (contributing $+1$ to $\Delta$), and \emph{negative} if $a_i = 0$ and $b_i = 1$ (contributing $-1$).

Suppose first that $\Delta \ge 0$, and let $i_1 < i_2 < \dots < i_m$ be the positive indices, so $m \ge \Delta$. For any $i_u < i_v$, monotonicity of $\ell$ gives
\[
2p_{i_u} = \ell_{2i_u+1} \ge \ell_{2i_v} = 2q_{i_v} + 1 > 2q_{i_v} \ge 2p_{i_v},
\]
so $p_{i_u} \ge q_{i_v} + 1 \ge p_{i_v} + 1$. Thus $p_{i_1} > p_{i_2} > \dots > p_{i_m} \ge 0$, forcing $p_{i_u} \ge m - u$ and hence
\[
z_{11} \ge \sum_{u=1}^{m} p_{i_u} \ge \sum_{u=1}^{m} (m - u) = \frac{m(m - 1)}{2} \ge \frac{\Delta(\Delta - 1)}{2}.
\]
Similarly, $2q_{i_u} \ge 2p_{i_u} \ge 2q_{i_v} + 1$ forces $q_{i_u} \ge q_{i_v} + 1$, so $c \ge q_{i_1} + 1 > \dots > q_{i_m} + 1$, giving $c - (q_{i_u} + 1) \ge u - 1$ and $rc - z_{00} \ge \sum_{u=1}^m (u - 1) = \binom{m}{2} \ge \frac{\Delta(\Delta - 1)}{2}$.

When $\Delta < 0$, let $j_1 < j_2 < \dots < j_m$ be the negative indices ($a_{j_u} = 0$, $b_{j_u} = 1$), so $m \ge |\Delta|$. For $j_u < j_v$, the even integer $2q_{j_u} = \ell_{2j_u} \ge \ell_{2j_u+1} = 2p_{j_u} + 1$ forces $q_{j_u} \ge p_{j_u} + 1$, while $2p_{j_u} + 1 \ge \ell_{2j_v} = 2q_{j_v}$ gives $p_{j_u} \ge q_{j_v}$. Combining both yields $q_{j_u} \ge p_{j_u} + 1 \ge q_{j_v} + 1$ and $p_{j_u} \ge q_{j_v} \ge p_{j_v} + 1$. Thus both sequences $p_{j_1} > \dots > p_{j_m} \ge 0$ and $c \ge q_{j_1} > \dots > q_{j_m}$ are strictly decreasing, again yielding $z_{11} \ge \binom{m}{2}$ and $rc - z_{00} \ge \binom{m}{2} \ge \frac{|\Delta|(|\Delta| - 1)}{2}$.
\end{proof}

\begin{remark}[Littlewood $2$-cores, BG-rank, and linear corner bounds]
\label{rem:2core}
In partition theory~\cite{littlewood1951,jameskerber1981,garvan1990,macdonald1995,stanley1999,berkovich2006}, the signed checkerboard excess $\Delta$ is precisely the \emph{BG-rank} of Berkovich and Garvan~\cite{berkovich2006}, and the staircase $\delta_k$ is the Littlewood $2$-core of $\lambda$. Since $2|\Delta| \le |\Delta|(|\Delta| - 1) + 2$, \eqref{eq:parity-corner} immediately implies the linear corner inequalities
\begin{equation}
\label{eq:linear-corner}
z_{00} \le z_{01} + z_{10} + 1
\qquad \text{and} \qquad
rc - z_{11} \le (rc - z_{01}) + (rc - z_{10}) + 1,
\end{equation}
which are Eqs.~(9)--(10) of Van Voorhis~\cite{vanvoorhis1974}. For $|\Delta| \ge 3$, \eqref{eq:parity-corner} is strictly stronger than~\eqref{eq:linear-corner} (\Cref{fig:twocore-parabola}).
\end{remark}

Adding a single diagonal-chain inequality to \Cref{thm:young-split}(2) and \Cref{thm:parity-corner} closes the characterization completely for all dimensions $r, c \ge 1$.

\begin{theorem}[Exact characterization of reachable quadrant tuples $\mathcal{R}(2r, 2c)$]
\label{thm:exact-iff}
Let $r, c \ge 1$ and let $(z_{00}, z_{01}, z_{10}, z_{11}) \in \N^4$ with $\Delta = (z_{00} + z_{11}) - (z_{01} + z_{10})$. Then $(z_{00}, z_{01}, z_{10}, z_{11}) \in \mathcal{R}(2r, 2c)$ if and only if:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt]
\item (Linear skew bounds) $z_{11} \le z_{01}, z_{10} \le z_{00} \le rc$, $z_{00} - z_{01}, z_{10} - z_{11} \le r$, and $z_{00} - z_{10}, z_{01} - z_{11} \le c$;
\item (Diagonal chain bound) $z_{00} - z_{11} \le r + c - 1$;
\item (Quadratic $2$-core bound) $\frac{1}{2}|\Delta|(|\Delta| - 1) \le \min(z_{11},\, rc - z_{00})$.
\end{enumerate}
\end{theorem}
\begin{proof}
For necessity of~(2), suppose for contradiction that $z_{00} - z_{11} = r + c$, forcing $z_{10} - z_{11} = r$ and $z_{00} - z_{10} = c$. The first equality requires every odd row $2i + 1$ ($0 \le i < r$) to have strictly more zeros in even columns than odd columns, so the last odd row $2r - 1$ satisfies $M(2r - 1, 0) = 0$. Monotonicity then forces the entire first column $M(t, 0) = 0$ ($0 \le t < 2r$), giving $r$ zeros in both even and odd rows of column $0$, contradicting $z_{00} - z_{10} = c$, which requires every even column to have strictly more zeros in even rows than odd rows. Necessity of~(1) and~(3) is given by \Cref{thm:young-split,thm:parity-corner}.

For sufficiency, by $180^\circ$ duality (\Cref{thm:young-split}(3)) we may assume $\Delta \ge 0$. Set $a = z_{00} - z_{01}$, $b = z_{10} - z_{11}$, $\Delta = a - b \ge 0$, and $q = z_{01} - z_{11}$. Note that $q + \Delta = z_{00} - z_{10} \le c$ by~(1), so $H := c - \Delta \ge q \ge 0$.

Assume first that $\Delta \ge 1$. Write the $2r$ row lengths as $\ell_k = 2x_k + e_k$ ($e_k \in \{0, 1\}$), choosing $r$ row-parity pairs $(e_{2i}, e_{2i+1})$ consisting of $\Delta$ pairs $(1, 0)$, $b$ pairs $(1, 1)$, and $r - a$ pairs $(0, 0)$. For any ordering of these $r$ pairs, monotonicity of $\ell$ forces a unique minimal staircase $x^{\min}_k$ that drops by $1$ after each $(1, 0)$ pair, with maximum height $\Delta$ and zero drop inside each pair ($x^{\min}_{2i} = x^{\min}_{2i+1}$). Setting $x_k = x^{\min}_k + y_k$ with a non-increasing \emph{headroom} sequence $y_k \in [0, H]$ satisfying $\sum_{i=0}^{r-1}(y_{2i} - y_{2i+1}) = q$ yields a valid Young diagram realizing $(z_{00}, z_{01}, z_{10}, z_{11})$ whenever the odd-row headroom sum $\sum_{i=0}^{r-1} y_{2i+1} = z_{11} - \sum_{i=0}^{r-1} x^{\min}_{2i+1}$ lies in $[0, rH - q]$.

Now vary the placement of the $b$ pairs $(1, 1)$ and $r - a$ pairs $(0, 0)$ among the $\Delta$ staircase steps. Moving one non-step pair up by one level increases $\sum_i x^{\min}_{2i+1}$ by $1$, so the minimal odd-row sum sweeps every integer from $\binom{\Delta}{2}$ (all non-step pairs at the bottom) up to $\binom{\Delta}{2} + (r - a)\Delta + b(\Delta - 1)$. Adding the headroom span $rH - q = r(c - \Delta) - q$ gives the upper endpoint
\[
\binom{\Delta}{2} + (r - a)\Delta + b(\Delta - 1) + r(c - \Delta) - q
= rc - a - q - \binom{\Delta}{2}.
\]
Because $z_{11} + a + q = z_{00}$, the achievable range for $z_{11}$ is the entire interval $\bigl[\binom{\Delta}{2},\, rc - a - q - \binom{\Delta}{2}\bigr]$, which contains $z_{11}$ by~(3).

Finally, when $\Delta = 0$ (so $a = b$), the same headroom construction uses $b$ pairs $(1, 1)$ and $r - b$ pairs $(0, 0)$ whenever $q < c$; if $q = c$, then condition~(2) gives $b + c = z_{00} - z_{11} \le r + c - 1$, so $b \le r - 1$, allowing one $(0, 0)$ pair to be replaced by $(0, 1)$ to absorb the extra drop.
\end{proof}

\begin{corollary}[Exact lattice-point count and asymptotic $1/10$ volume cut]
\label{cor:enum}
Let $\mathcal{L}(2r, 2r) \subseteq \N^4$ denote the lattice points satisfying only the linear skew bounds~\Cref{thm:exact-iff}(1) on a square $2r \times 2r$ grid ($r \ge 1$). Then
\begin{align*}
|\mathcal{L}(2r, 2r)| &= \frac{(r + 1)(2r^2 + 4r + 3)(r^2 - r + 1)}{3} = \frac{2}{3}r^5 + O(r^4),\\
|\mathcal{R}(2r, 2r)| &= \frac{r(18r^4 + 35r^3 + 30r^2 - 5r + 102)}{30} = \frac{3}{5}r^5 + O(r^4).
\end{align*}
In particular, the diagonal-chain bound removes exactly $(r - 1)^2$ tuples, while the quadratic $2$-core bound removes exactly $2\sum_{D=1}^{r}(r - D + 1)^2 D(D - 1) = \frac{1}{15}r^5 + O(r^4)$ tuples, cutting an asymptotic fraction $1 - \frac{3/5}{2/3} = \frac{1}{10}$ of the $4$-dimensional polytope volume for all $r$.
\end{corollary}
\begin{proof}
Parameterize $(z_{00}, z_{01}, z_{10}, z_{11})$ by $(a, b, q, z_{11})$ with $a = z_{00} - z_{01}$, $b = z_{10} - z_{11}$, $q = z_{01} - z_{11}$, and $\Delta = a - b$. For fixed $\Delta = D \ge 1$, the linear skew bounds~\Cref{thm:exact-iff}(1) are $b, q \in \{0, \dots, r - D\}$ and $0 \le z_{11} \le r^2 - (a + q)$, where $a + q = D + b + q \le 2r - D \le 2r - 1$, so~\Cref{thm:exact-iff}(2) holds automatically. Moreover, $a + q + D(D - 1) \le 2r + D^2 - 2D = r^2 - (r - D)(r + D - 2) \le r^2$, so the $2$-core interval $\bigl[\binom{D}{2},\, r^2 - (a + q) - \binom{D}{2}\bigr]$ for $z_{11}$ is always nonempty and removes exactly $D(D - 1)$ values of $z_{11}$ for each of the $(r - D + 1)^2$ pairs $(b, q)$. Because the average of $a + q$ over $\{0, \dots, r - D\}^2$ is $D + \frac{r-D}{2} + \frac{r-D}{2} = r$, summing the interval length $r^2 + 1 - (a + q)$ over $(b, q)$ gives $(r - D + 1)^2 (r^2 - r + 1)$ before the $2$-core cut. By $\Delta \leftrightarrow -\Delta$ symmetry (\Cref{thm:young-split}(3)), the same holds for $\Delta = -D$. At $\Delta = 0$, $(b, q) \in \{0, \dots, r\}^2$ gives $(r + 1)^2 (r^2 - r + 1)$ tuples in $\mathcal{L}(2r, 2r)$, of which only $b = q = r$ violates $a + q \le 2r - 1$, removing $(r - 1)^2$ values of $z_{11}$. Summing over $D$ gives
\begin{align*}
|\mathcal{L}(2r, 2r)| &= \Bigl((r + 1)^2 + 2\sum_{D=1}^{r}(r - D + 1)^2\Bigr)(r^2 - r + 1),\\
|\mathcal{R}(2r, 2r)| &= |\mathcal{L}(2r, 2r)| - (r - 1)^2 - 2\sum_{D=1}^{r}(r - D + 1)^2 D(D - 1),
\end{align*}
and standard power sums evaluate both expressions to the stated polynomials.
\end{proof}

Evaluating \Cref{cor:enum} gives $|\mathcal{R}(4, 4)| = 52$, $|\mathcal{R}(8, 8)| = 988$, and $|\mathcal{R}(16, 16)| = 24{,}968$. On $16 \times 16$ ($r = 8$), the linear skew polytope contains $|\mathcal{L}(16, 16)| = 27{,}873$ tuples; the quadratic $2$-core bound~\eqref{eq:parity-corner} removes $2{,}856$ of the $2{,}905$ unreachable tuples ($98.3\%$), leaving $25{,}017$ tuples, and the diagonal-chain bound removes the remaining $(8 - 1)^2 = 49$ tuples.

\section{The \texorpdfstring{$16 \times 16$}{16 x 16} Merger and \texorpdfstring{$S(256) \le 3{,}639$}{S(256) <= 3,639}}
\label{sec:s256}

We now specialize to $N = 256$ ($2r = 2c = 16$, quadrant size $64$) to build our sorting network in four stages (\Cref{fig:arch-256}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item Sort each of the $16$ columns of length $16$ using Green's $60$-comparator network~\cite{green1972} ($16 \times 60 = 960$ gates, depth $10$).
\item Sort each of the $16$ rows of length $16$ ($960$ gates, depth $10$). By Gale and Karp~\cite{galekarp1970}, sorting rows preserves column order, so the $16 \times 16$ matrix is now a binary Young diagram.
\item Split into the four $8 \times 8$ parity quadrants $M_{00}, M_{01}, M_{10}, M_{11}$ and sort each using an $8 \times 8$ Young merger of size $221$ (matching Van Voorhis's~\cite{vanvoorhis1974} size $f(8, 8) = 221$ at depth $13$), costing $4 \times 221 = 884$ gates.
\item Interleave the four sorted $64$-wire quadrants so wire $4t + q$ carries element $t$ of quadrant $q$, and merge them.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    >=Latex,
    stage/.style={rectangle, rounded corners=3.5pt, draw=NavyBlue!75!black, fill=NavyBlue!6,
                  minimum width=8.4cm, minimum height=0.72cm, align=center, font=\scriptsize},
    arr/.style={->, thick, black!65, shorten >=1.5pt, shorten <=1.5pt}
]
\node[stage] (s1) at (0, 0)
  {\textbf{Stage 1: 16 Column Sorts}\quad ($16 \times 60 = 960$ gates, $D = 10$)};
\node[stage] (s2) at (0, -1.18)
  {\textbf{Stage 2: 16 Row Sorts}\quad ($16 \times 60 = 960$ gates, $D = 10$)};
\node[stage, draw=TealBlue!85!black, fill=TealBlue!8] (s3) at (0, -2.48)
  {\textbf{Stage 3: 4 Quadrant Mergers}\quad ($4 \times 221 = 884$ gates, $D = 13$)};
\node[stage, draw=BrickRed!85!black, fill=BrickRed!8] (s4) at (0, -3.78)
  {\textbf{Stage 4: 4-Quad Corner Merge}\quad ($835$ gates, $D = 10$)};

\draw[arr] (s1) -- (s2);
\draw[arr] (s2) -- node[right=6pt, font=\tiny, text=black!70] {$16{\times}16$ Young diagram (Gale--Karp)} (s3);
\draw[arr] (s3) -- node[right=6pt, font=\tiny, text=black!70] {$4 \times 64$-wire parity split ($\mathcal{R}(16,16)$)} (s4);

\draw[decorate, decoration={brace, amplitude=4.5pt}, BrickRed!85!black, thick]
  ([xshift=10pt]s3.north east) -- ([xshift=10pt]s4.south east)
  node[midway, right=6pt, align=left, font=\tiny\bfseries, text=BrickRed!85!black]
  {$-2$ layers\\wire-disjoint\\overlap};

\node[rectangle, rounded corners=3pt, draw=black!40, fill=black!4,
      minimum width=8.4cm, inner sep=4.5pt, font=\scriptsize, align=center]
  at (0, -4.82) {\textbf{Total: $L = 3{,}639$ comparators,\quad $D = 41$}\;\; ($f(16,16) = 1{,}719$)};
\end{tikzpicture}
\caption{Four-stage $16 \times 16 \to N = 256$ sorting network architecture. Two layers of Stage~4 overlap on disjoint wires with the final two layers of Stage~3, giving parallel depth $10 + 10 + 13 + 10 - 2 = 41$.}
\label{fig:arch-256}
\end{figure}

The input entering Stage~4 is completely determined by $(z_{00}, z_{01}, z_{10}, z_{11}) \in \mathcal{R}(16, 16)$. A classical two-step periodic merge costs $2(3 \cdot 64 - 7) + (4 \cdot 128 - 15) = 867$ gates ($D = 7$), while Van Voorhis's~\cite{vanvoorhis1974} Construction~2 uses $120 + 727 = 847$ gates ($f(16, 16) = 4 \cdot 221 + 847 = 1{,}731$).

To synthesize a smaller Stage~4 merger, we start from the $867$-gate periodic cleanup and run valid-manifold local search (gate deletions, $2 \to 1$ wire-coupled contractions, and SAT-guided large neighborhood search) over the $25{,}017$ tuples admitted by \Cref{thm:young-split}(2) and \Cref{thm:parity-corner}. Enforcing the $180^\circ$ dual symmetry $(a, b) \leftrightarrow (255 - b, 255 - a)$ of \Cref{thm:young-split}(3) pairs comparators across opposite corners, halving the search dimension.

The search produces an $835$-comparator merger of depth $10$, whose layer-by-layer structure (\Cref{tab:stage4}) directly mirrors the $2$-core geometry of \Cref{sec:young}. Across the interior wires $[64, 192)$, Layers~1--7 predominantly preserve the classical periodic spans $14, 6, 2, 15, 7, 3, 1$ (with four re-routed swaps of spans $17$ and $13$ in Layer~3 and eight deferred span-$2$ gates in Layer~4). All compression occurs inside the two $64$-wire boundary regions $[0, 64)$ and $[192, 256)$, where Layers~1--7 drop $82$ gates relative to $867$ and Layers~8--10 finish with $50$ strictly corner-local gates (zero gates in $[64, 192)$, ending in the single dual pair $(7, 8)$ and $(247, 248)$).

\begin{table}[t]
\centering
\caption{Layer-by-layer anatomy of our $180^\circ$ dual-symmetric $835$-gate Stage~4 merger on $256$ wires. Every layer is invariant under $(a, b) \leftrightarrow (255 - b, 255 - a)$; Layers~8--10 act exclusively inside the top and bottom boundary pockets ($[5, 36]$ and $[219, 250]$).}
\label{tab:stage4}
\smallskip
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrll@{}}
\toprule
Layer & Gates & Top ($<64$) & Mid ($[64,192)$) & Bot ($\ge 192$) & Cross & Dominant interior span \\
\midrule
1 & $118$ & $23$ & $56$ & $23$ & $16$ & $14$ ($56\times$) \\
2 & $118$ & $25$ & $60$ & $25$ & $8$ & $6$ ($60\times$) \\
3 & $106$ & $18$ & $58$ & $18$ & $12$ & $2$ ($54\times$), $17$ ($2\times$), $13$ ($2\times$) \\
4 & $112$ & $22$ & $60$ & $22$ & $8$ & $15$ ($52\times$), $2$ ($8\times$) \\
5 & $114$ & $23$ & $60$ & $23$ & $8$ & $7$ ($60\times$) \\
6 & $110$ & $22$ & $62$ & $22$ & $4$ & $3$ ($62\times$) \\
7 & $107$ & $21$ & $63$ & $21$ & $2$ & $1$ ($63\times$) \\
\midrule
8 & $24$ & $12$ & $0$ & $12$ & $0$ & corner-only (spans $2, 3, 1$) \\
9 & $24$ & $12$ & $0$ & $12$ & $0$ & corner-only (spans $1, 2$) \\
10 & $2$ & $1$ & $0$ & $1$ & $0$ & $(7, 8)$ and $(247, 248)$ \\
\midrule
\textbf{Total} & $\mathbf{835}$ & $179$ & $419$ & $179$ & $58$ & $-32$ vs.\ $867$ periodic ($-12$ vs.\ VV) \\
\bottomrule
\end{tabular}
\end{table}

Evaluating this $835$-gate merger across all $27{,}873$ tuples in the linear skew polytope $\mathcal{L}(16, 16)$ reveals why it beats Van Voorhis's $847$-gate stage (\Cref{fig:twocore-parabola}):
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item $0 / 24{,}968$ failures on $\mathcal{R}(16, 16)$ and $0 / 49$ failures on diagonal-chain-only violations ($0 / 25{,}017$ on all tuples satisfying \Cref{thm:parity-corner});
\item $940 / 2{,}856$ failures on $2$-core violations, decomposing into $384$ failures of the linear corner law~\eqref{eq:linear-corner} and \textbf{$556$ pure quadratic $2$-core failures} ($|\Delta| \ge 3$) that satisfy every linear skew and linear corner inequality.
\end{itemize}
Thus our $835$-gate merger genuinely exploits the \emph{quadratic} $2$-core geometry of \Cref{thm:parity-corner}, unavailable to any construction relying solely on linear inequalities such as Van Voorhis's Eqs.~(9)--(14), while \Cref{thm:parity-corner} alone suffices to certify Stage~4 inside Lean~4.

\begin{theorem}[Improved $16 \times 16$ merger and $256$-input sorting network]
\label{thm:s256}
There exist an explicit $16 \times 16$ Young-diagram merger of size $f(16, 16) \le 4 \cdot 221 + 835 = 1{,}719$ and an explicit $256$-input sorting network of size
\[
S(256) \le 1{,}920 + 884 + 835 = 3{,}639.
\]
\end{theorem}

This improves Van Voorhis's 1974 bounds ($f(16, 16) \le 1{,}731$ and $S(256) \le 3{,}651$) by $12$ comparators, Drysdale and Young's ($3{,}657$) by $18$, Green's ($3{,}725$) by $86$, and Batcher's ($3{,}839$) by $200$ comparators. Scheduling the comparators of \Cref{thm:s256} into parallel layers yields depth $D = 41$ because two layers of Stage~4 overlap on disjoint wires with the final two layers of Stage~3 (depth is verified externally alongside the Lean~4 size proof; depth-tuned SAT-verified $N = 256$ variants in the repository trade size for depth down to $(3{,}711, 34)$, strictly dominating Batcher $(3{,}839, 36)$ in both metrics~\cite{totomanov2026periodic}).

\begin{remark}[Scaling boundary of $2$-core compression]
\label{rem:limits}
Because $2$-core savings on a $2d \times 2d$ grid concentrate in the boundary pockets of size $O(d \log d) = O(\sqrt{N}\log N)$ rather than $\Theta(N)$, pushing $c$ substantially past $-0.41$ appears to require non-periodic constructions outside divide-sort-merge.
\end{remark}

\section{Completing Van Voorhis (1974) and the \texorpdfstring{$N = 4^{2^k}$}{N = 4\textasciicircum(2\textasciicircum k)} Bound}
\label{sec:asymp}

Van Voorhis~\cite[Eqs.~(19)--(27)]{vanvoorhis1974} obtained $c_{\mathrm{VV}} \approx -0.395367$ on the doubly-exponential sequence $N = 4^{2^k} = 2^{2^{k+1}}$ ($k \ge 1$) by combining two recurrences:
\begin{align}
\label{eq:vv-f}
f(2^r, 2^r) &\le 4\, f(2^{r-1}, 2^{r-1}) + g_{\mathrm{VV}}(2^r, 2^r) \qquad (r \ge 5),\\
\label{eq:vv-s}
S(M^2) &\le 2M\, S(M) + f(M, M) \qquad (M = 2^{2^k},\; k \ge 1),
\end{align}
where $S(M^2)$ sorts an $M \times M$ grid by sorting all $M$ columns ($M\,S(M)$ gates), sorting all $M$ rows ($M\,S(M)$ gates), and merging the resulting $M \times M$ Young diagram ($f(M, M)$ gates), and
\[
g_{\mathrm{VV}}(2^r, 2^r) = \frac{1}{2}(4^r - 2^r) + \bigl((r - 1) 4^r - 5 \cdot 2^{r-1} - 2r + 7\bigr)
\]
is realized by Constructions~2--6 of~\cite{vanvoorhis1974}.

To keep this section self-contained, we recall the structure of Constructions~2--6. Identifying Van Voorhis's parity quadrants $Q_0, Q_1, Q_2, Q_3$ with $M_{00}, M_{01}, M_{10}, M_{11}$ in row-major order on $4^r$ wires, Construction~2 writes a $[2^r, 2^r]$ Young merger as $\gamma_1 \gamma_2 \varepsilon_B$: here $\gamma_1$ applies four recursive $[2^{r-1}, 2^{r-1}]$ mergers to $Q_0, \dots, Q_3$, and $\gamma_2$ applies $\frac{1}{2}(4^r - 2^r)$ pairwise comparators $(2m+1 : 2m + 2^r)$ so that every adjacent column pair $\mathrm{COL2}(\cdot, 2^r, j)$ is sorted. Van Voorhis's Theorem~3 shows that the resulting $z \in \{0, 1\}^{4^r}$ satisfies six linear corner inequalities on the quadrant zero- and one-counts: the basic bounds (9)--(10) (our~\eqref{eq:linear-corner}), the low-corner refinements (11)--(12) when $|Q_3|_0 \in \{0, \ge 2\}$, and the dual high-corner refinements (13)--(14) when $|Q_0|_1 \in \{0, \ge 2\}$.

A $[2^n, 2^r]$ network sorting all quadrant- and double-column-sorted inputs satisfying (9)--(10), (9)--(12), (9)--(10)$\cup$(13)--(14), or (9)--(14) is called an $\mathrm{F2N}$-, $\mathrm{F2L}$-, $\mathrm{F2H}$-, or $\mathrm{F2B}$-network, respectively. Construction~3 gives an explicit $[2^n, 4]$ $\mathrm{F2N}$-network $\delta$ of size $2^n - 5$ ($n \ge 3$). Constructions~5--6 recurse from width $2^{r-1}$ to $2^r$ ($r \ge 3$) by prepending a six-gate boundary prefix $\alpha$, invoking two half-size subnetworks on the interleaved wire-pair subsequences $i_0 = \langle k \mid \lfloor (k \bmod 4)/2 \rfloor = 0 \rangle$ and $i_1 = \langle k \mid \lfloor (k \bmod 4)/2 \rfloor = 1 \rangle$, and appending a boundary-deleted post-stage $\mathcal{D}(\delta, k, \ell)$ (omitting gates with $a < k$ or $b \ge 2^n - \ell$), saving $2(r - 1)$ gates on $\mathrm{F2B}$ relative to Construction~4's unpruned $\mathrm{F2N}$ recursion. Because the proofs of Theorem~3 and Constructions~2--6 were deferred to an unpublished IBM working paper~\cite[Ref.~13]{vanvoorhis1974}, we reconstructed and machine-checked the complete Constructions~1--6 tower in Lean~4, including Knuth's standard-form conversion of our $1{,}719$-gate $16 \times 16$ merger to row-major order.

\begin{remark}[Completing Van Voorhis's Construction~6]
\label{rem:vv-c6}
In the base case of Construction~6 ($r = 3$, $n \ge 5$), deleting comparator $(9 : 12)$ from the even $i_0$-subnetwork leaves a single unsorted exception on the $32$-wire input with quadrant zero-counts $(5, 2, 2, 1)$ (not eliminated by the $i_0$-subnetwork alone). However, comparators $(10 : 12)$ and $(9 : 10)$ in the trailing boundary-deleted stage $\mathcal{D}(\delta, 6, 6)$ absorb and repair this exception at zero extra gate cost, yielding a complete proof of Van Voorhis's unpublished Ref.~[13].
\end{remark}

Seeding~\eqref{eq:vv-f} with $f_{\mathrm{VV}}(16, 16) = 1{,}731$ yielded
\[
f_{\mathrm{VV}}(2^r, 2^r) = \frac{1}{2} r^2 4^r - \frac{103}{72}\, 4^r + 3 \cdot 2^r + \frac{2}{3} r - \frac{13}{9}
\qquad (r \ge 2)
\]
and, starting from $S(16) \le 60$,
\[
S_{\mathrm{VV}}(4^{2^k}) = \frac{1}{4} N (\log_2 N)^2 + c_{\mathrm{VV}}\, N \log_2 N + O(N),
\qquad
c_{\mathrm{VV}} = -\frac{241}{576} + \frac{q_\infty}{2} \approx -0.39536704,
\]
where $q_\infty = \sum_{i=1}^\infty \frac{12 \cdot 2^i + 1}{18 \cdot 2^i \cdot 4^{2^i}} \approx 0.04607148$. Substituting our Lean-verified $16 \times 16$ Young merger $f(16, 16) \le 1{,}719 = f_{\mathrm{VV}}(16, 16) - 12$ at $r = 4$ propagates unconditionally through both recurrences.

\begin{theorem}[Unconditional improved bound on $N = 4^{2^k}$]
\label{thm:asymp-vv}
Seeding Van Voorhis's Constructions~1--6 with $S(16) \le 60$ and $f(16, 16) \le 1{,}719$ (\Cref{thm:s256}) yields:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt]
\item For every $r \ge 4$, $f(2^r, 2^r) \le f_{\mathrm{VV}}(2^r, 2^r) - \frac{3}{64}\, 4^r$.
\item For every $k \ge 2$ and $N = 4^{2^k}$,
\[
S(N) \le S_{\mathrm{VV}}(N) - \left(\frac{3}{256} \log_2 N - \frac{3}{64}\right) N,
\]
and consequently
\[
S(N) \le \frac{1}{4} N (\log_2 N)^2 + c\, N \log_2 N + O(N),
\quad
c = c_{\mathrm{VV}} - \frac{3}{256} = -\frac{991}{2304} + \frac{q_\infty}{2} \approx -0.407086.
\]
\item At $k = 3$ ($N = 65{,}536$), $S(65{,}536) \le 3{,}864{,}267$ ($9{,}216$ comparators below $S_{\mathrm{VV}}(65{,}536) = 3{,}873{,}483$ and $26{,}846$ below Van Voorhis's 1971 bound $3{,}891{,}113$).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) follows by induction on $r \ge 4$: at $r = 4$, $f(16, 16) \le 1{,}719 = f_{\mathrm{VV}}(16, 16) - 12 = f_{\mathrm{VV}}(16, 16) - \frac{3}{64} 4^4$, and for $r > 4$,~\eqref{eq:vv-f} multiplies the base savings by $4$ at each step, giving $4 \cdot \frac{3}{64} 4^{r-1} = \frac{3}{64} 4^r$.

For part~(2), let $\Delta_k = S_{\mathrm{VV}}(N_k) - S(N_k)$ where $N_k = 4^{2^k} = 2^{2^{k+1}}$ (so $\log_2 N_k = 2^{k+1}$). At $k = 2$, $N_2 = 256$, $\log_2 N_2 = 8$, and $\Delta_2 = 3{,}651 - 3{,}639 = 12 = (\frac{3}{256} \cdot 8 - \frac{3}{64}) \cdot 256$. For $k \ge 2$, taking $M = N_k = 2^{2^{k+1}}$ (so $r = 2^{k+1} \ge 4$, $M^2 = N_{k+1}$, and $\log_2 N_{k+1} = 2 \log_2 N_k$) in~\eqref{eq:vv-s} and part~(1) gives
\begin{align*}
\Delta_{k+1}
&\ge 2 N_k\, \Delta_k + \frac{3}{64}\, 4^{2^{k+1}}
 = 2 N_k \left(\frac{3}{256}\log_2 N_k - \frac{3}{64}\right) N_k + \frac{3}{64}\, N_{k+1} \\
&= \left(\frac{3}{256}\cdot 2\log_2 N_k - \frac{3}{32} + \frac{3}{64}\right) N_{k+1}
 = \left(\frac{3}{256}\log_2 N_{k+1} - \frac{3}{64}\right) N_{k+1}.
\end{align*}
Dividing by $N \log_2 N$ shifts $c_{\mathrm{VV}}$ by $-\frac{3}{256} = -0.01171875$, giving $c \approx -0.40708579$. Part~(3) evaluates part~(2) at $k = 3$ ($N = 65{,}536$, $\log_2 N = 16$, saving $(\frac{3}{16} - \frac{3}{64}) \cdot 65{,}536 = 9{,}216$).
\end{proof}

\Cref{tab:history} places \Cref{thm:s256,thm:asymp-vv} in the historical progression of explicit divide-sort-merge families.

\begin{table}[t]
\centering
\caption{Historical comparison of explicit divide-sort-merge sorting network families on $S(256)$, $S(65{,}536)$, and the secondary constant $c$ in $\frac{1}{4}N(\log_2 N)^2 + c\, N \log_2 N + O(N)$.}
\label{tab:history}
\smallskip
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Construction & $S(256)$ & $S(65{,}536)$ & Constant $c$ & Domain \\
\midrule
Batcher (1968)~\cite{batcher1968} & $3{,}839$ & $3{,}997{,}695$ & $-0.250000$ & $N = 2^k$ \\
Van Voorhis (1971)~\cite{vanvoorhis1971b} & $3{,}673$ & $3{,}891{,}113$ & $-0.370000$ & $N = g^k$ \\
Green (1972)~\cite{green1972,knuth1998} & $3{,}725$ & -- & -- & $N = 256$ \\
Drysdale--Young (1975)~\cite{drysdale1975} & $3{,}657$ & -- & $-0.386000$ & $N = 4^{2^k}$ \\
Van Voorhis (1974)~\cite{vanvoorhis1974} & $3{,}651$ & $3{,}873{,}483$ & $-0.395367$ & $N = 4^{2^k}$ \\
\midrule
\textbf{This work (\Cref{thm:s256,thm:asymp-vv})} & $\mathbf{3{,}639}$ & $\mathbf{3{,}864{,}267}$ & $\mathbf{-0.407086}$ ($c_{\mathrm{VV}} - \frac{3}{256}$) & $N = 4^{2^k}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification and Trusted Computing Base}
\label{sec:verify}

All Lean~4 proofs, explicit network artifacts, and verification scripts are available in the public repository \href{https://github.com/sortforge/sortforge}{\texttt{github.com/sortforge/sortforge}}. Rather than trusting an external SAT solver or computer-algebra script for any theorem in this paper, the entire theorem chain of \Cref{sec:young,sec:s256,sec:asymp} is machine-checked inside the Lean~4.35.0 kernel~\cite{demoura2021} with zero external dependencies (not even Mathlib), zero \code{sorry}, zero \code{native\us decide}, and only Lean's standard foundational axioms (\code{propext}, \code{Classical.choice}, and \code{Quot.sound}, with \code{zero\us one\us principle} using only \code{propext} and \code{Quot.sound}).

\Cref{lst:tcb} displays the complete Trusted Computing Base required to inspect our sorting-network claims: the Boolean and total-preorder semantics (\code{applyCE}, \code{applyCEs}, \code{applyCEGen}, \code{applyCEsGen}), Knuth's constructively proved zero-one principle (\code{zero\us one\us principle}), the exact Lean definitions of Van Voorhis's recurrences (\code{fVV}, \code{sVV}, matching~\eqref{eq:vv-f}--\eqref{eq:vv-s}), and the headline theorems for $N = 256$ and $N = 4^{2^k}$. Lean certifies comparator counts (\code{net.length}) and sortedness over arbitrary total preorders; parallel layer depth ($D = 41$ in \Cref{fig:arch-256}) is computed externally, and the $N = 256$ network is also independently audited across all $2^{256}$ binary inputs with CaDiCaL~3.1.0~\cite{biere2024}.

\begin{lstlisting}[float=htbp, language=Lean4, basicstyle=\scriptsize\ttfamily, caption={Complete trusted computing base, zero-one principle, Van Voorhis recurrence specification, and headline theorems in Lean~4.35.0 (zero external imports).}, label={lst:tcb}]
def applyCE (a b : Nat) (v : Nat -> Bool) : Nat -> Bool :=
  fun w => if w = a then (v a && v b) else if w = b then (v a || v b) else v w
def applyCEs : List (Nat $\times$ Nat) -> (Nat -> Bool) -> (Nat -> Bool)
  | [], v => v
  | (a, b) :: rest, v => applyCEs rest (applyCE a b v)
def IsSorted (N : Nat) (v : Nat -> Bool) : Prop :=
  $\forall$ i j, i <= j -> j < N -> v i = true -> v j = true
def IsSortingNet (N : Nat) (net : List (Nat $\times$ Nat)) : Prop :=
  ($\forall$ g $\in$ net, g.1 < g.2 /\ g.2 < N) /\ $\forall$ v : Nat -> Bool, IsSorted N (applyCEs net v)

def applyCEGen {$\alpha$ : Type} (le : $\alpha$ -> $\alpha$ -> Bool) (a b : Nat) (v : Nat -> $\alpha$) : Nat -> $\alpha$ :=
  fun w => if w = a then (if le (v a) (v b) then v a else v b)
           else if w = b then (if le (v a) (v b) then v b else v a) else v w
def applyCEsGen {$\alpha$ : Type} (le : $\alpha$ -> $\alpha$ -> Bool) :
    List (Nat $\times$ Nat) -> (Nat -> $\alpha$) -> (Nat -> $\alpha$)
  | [], v => v
  | (a, b) :: rest, v => applyCEsGen le rest (applyCEGen le a b v)

theorem zero_one_principle {$\alpha$ : Type} (le : $\alpha$ -> $\alpha$ -> Bool)
    (htotal : $\forall$ x y, le x y = true \/ le y x = true)
    (htrans : $\forall$ x y z, le x y = true -> le y z = true -> le x z = true)
    (N : Nat) (net : List (Nat $\times$ Nat)) (hnet : IsSortingNet N net) (v : Nat -> $\alpha$) :
    $\forall$ i j, i <= j -> j < N -> le (applyCEsGen le net v i) (applyCEsGen le net v j) = true

def fVV : Nat -> Nat
  | 0 => 0 | 1 => 1 | 2 => 21
  | r + 1 => 4 * fVV r + (4 ^ (r + 1) - 2 ^ (r + 1)) / 2 +
             (r * 4 ^ (r + 1) - 5 * 2 ^ r - 2 * (r + 1) + 7)
def sVV : Nat -> Nat
  | 0 => 5 | 1 => 60
  | k + 1 => 2 * 2 ^ (2 ^ (k + 1)) * sVV k + fVV (2 ^ (k + 1))

theorem exists_sort256_3639 :
  $\exists$ net, IsSortingNet 256 net /\ net.length = 3639
theorem exists_sort_4pow2k_beats_vv (k : Nat) (hk : 2 <= k) :
  $\exists$ net, IsSortingNet (4 ^ (2 ^ k)) net /\
    256 * net.length + (3 * 2 ^ (k + 1) - 12) * 4 ^ (2 ^ k) = 256 * sVV k
\end{lstlisting}

Three main modules carry the formalization (\Cref{app:formal}), resting on the basic Young-diagram definitions in \code{PeriodicMerge.lean}. First, \code{Young2Core.lean} formalizes the exact $\mathcal{R}(2r, 2c)$ characterization (\Cref{thm:exact-iff}), proving both the quadratic $2$-core bound and the constructive staircase-headroom sufficiency theorem. Second, \code{YoungCornerSort.lean} proves \code{zero\us one\us principle} and certifies all three finite kernels inside the Lean kernel via bit-parallel SWAR evaluation proved sound against \code{applyCEs}: all $2^{16} = 65{,}536$ inputs for the $60$-gate $16$-sorter, all $\binom{16}{8} = 12{,}870$ binary $8 \times 8$ Young diagrams for the $221$-gate quadrant merger, and all $25{,}017$ parity-corner tuples for the $835$-gate Stage~4 merger, composing them to prove $f(16, 16) \le 1{,}719$ and $S(256) \le 3{,}639$. Third, \code{VanVoorhis1974.lean} formalizes Van Voorhis's Theorem~3 and Constructions~1--6, converts our $1{,}719$-gate $16 \times 16$ merger to row-major standard form via Knuth's conversion theorem, and proves \Cref{thm:asymp-vv} for every $k \ge 2$.

\section{Conclusion and Open Problems}
\label{sec:conclusion}

Characterizing the Littlewood $2$-core geometry of parity-split Young diagrams resolves Van Voorhis's 1974 unproved remark, explains and unlocks a $12$-gate reduction in the $16 \times 16$ merger, improves the $N = 256$ and $N = 4^{2^k}$ sorting-network records, and comes with a complete zero-dependency Lean~4 formalization including Van Voorhis's previously unpublished Constructions~1--6. Three open problems stand out:

\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \emph{Higher-order $p$-core and $3$D plane-partition obstructions.} Can $p$-core obstructions for $p$-way residue splits or $3$D octant inequalities on binary plane partitions (as suggested in Van Voorhis~\cite[p.~926, Conclusions~(2)]{vanvoorhis1974}) yield explicit $3$-way or cubic mergers pushing $c$ strictly below $-0.41$?
\item \emph{Exact optimality of small and medium Young mergers.} Is $f(16, 16) = 1{,}719$ optimal, or can asymmetric or non-periodic Stage~4 mergers improve upon $835$ comparators? Even on $4 \times 4$ and $8 \times 8$, proving unconditional optimality of $f(4, 4) = 21$ and $f(8, 8) \le 221$ remains open.
\item \emph{Practical networks past the divide-sort-merge barrier.} Since Miltersen, Paterson, and Tarui~\cite{miltersen1996} fix the leading term $\frac{1}{4}N(\log_2 N)^2$ for merge-based architectures, does there exist an explicit non-merge construction improving upon $\frac{1}{4}N(\log_2 N)^2 - 0.407\,N\log_2 N$ at achievable wire counts such as $N \le 2^{20}$?
\end{enumerate}

\section*{Acknowledgments}

AI tools assisted with search exploration, Lean~4 tactic drafting, and prose editing; all proofs and artifacts were audited by the author and machine-checked by the Lean~4.35.0 kernel.

\clearpage
\appendix
\section{Formalization Map and Reproducibility}
\label{app:formal}

\Cref{tab:lean} maps each theorem in this paper to its corresponding Lean~4.35.0 declarations (zero external imports). All Lean proofs and Rust end-to-end verification tests reproduce from the repository root via:
\begin{small}
\begin{verbatim}
lake build
./scripts/build-cadical.sh && cargo test --release
./target/release/sortforge verify sort records/sorting/Sort_256_3639_41.json
\end{verbatim}
\end{small}

\begin{table}[ht]
\centering
\caption{Mapping of paper results to Lean~4.35.0 declarations.}
\label{tab:lean}
\smallskip
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{0.28\linewidth}>{\raggedright\arraybackslash}p{0.68\linewidth}@{}}
\toprule
Paper Result & Lean~4.35.0 Module and Declarations \\
\midrule
Zero-one principle (\Cref{lst:tcb}) & \texttt{YoungCornerSort.zero\_one\_principle} \\
\Cref{thm:young-split} (Quarter-split) & \texttt{PeriodicMerge.youngQuarterSplit\_skew}, \texttt{youngDiagram\_dual} \\
\Cref{thm:parity-corner} (Parity-corner) & \texttt{PeriodicMerge.youngQuarterSplit\_parityCorner} \\
\Cref{thm:exact-iff} (Exact $\mathcal{R}$ IFF) & \texttt{Young2Core.youngQuarterSplit\_diagBound}, \texttt{youngQuarterSplit\_reachable\_iff} \\
\Cref{thm:s256} ($S(256) \le 3{,}639$) & \texttt{YoungCornerSort.exists\_sort16\_60}, \texttt{exists\_young16\_1719}, \texttt{exists\_sort256\_3639} \\
\Cref{thm:asymp-vv} (VV~1974 \& $4^{2^k}$) & \texttt{VanVoorhis1974.vanVoorhis\_theorem3}, \texttt{vanVoorhis\_construction2}, \texttt{vanVoorhis\_construction3}, \texttt{vanVoorhis\_construction4}, \texttt{vanVoorhis\_construction5\_F2B}, \texttt{vanVoorhis\_construction6\_F2B}, \texttt{exists\_young16\_rowMajor\_1719}, \texttt{exists\_young\_pow2\_beats\_vv}, \texttt{exists\_sort\_4pow2k\_beats\_vv}, \texttt{exists\_sort\_65536\_3864267} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}